\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.15cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Free group ball projections: uniform bounds only at the Hilbert exponent},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Free groups, ball projections, Fourier multipliers, noncommutative Lp, free probability}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Free group ball projections: uniform bounds only at the Hilbert exponent]{Free group ball projections: uniform bounds only at the Hilbert exponent}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\E}{\mathbb E}

\providecommand{\N}{\mathbb N}
\providecommand{\E}{\mathbb E}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\F}{\mathbb F}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cb}{\mathrm{cb}}
\begin{document}
\begin{abstract}
We prove that the standard word-length ball Fourier projections on every nonabelian finitely generated free group are uniformly bounded on the full noncommutative \(L^p\)-space, \(1<p<\infty\), exactly for \(p=2\). Their ordinary and completely bounded norms grow at least as \(c_pN^{|1/p-1/2|/8}\) and \(c_pN^{|1/p-1/2|/3}\), respectively, uniformly in rank.
\end{abstract}
\maketitle

\section{Introduction}
Let \(\F_r\) be the free group on \(r\ge2\) generators, \(|g|\) its standard reduced word length, and \(L\F_r\) its group von Neumann algebra with canonical trace \(\tau(\lambda_g)=1_{\{g=e\}}\). Define the fixed, unmodulated projections
\[
 S_N(\lambda_g)=1_{\{|g|\le N\}}\lambda_g,\qquad N\in\N\cup\{0\},
\]
and let \(\|S_N\|_{\cb,p}\) be the supremum of the norms of \(\operatorname{id}_{M_k}\otimes S_N\) on \(L^p(M_k\bar\otimes L\F_r)\). We write \(\tr_k\) for the normalized matrix trace and \(\operatorname{Tr}_k=k\tr_k\) for the usual trace; they give the same operator norm. The projections have norm one at \(p=2\) by orthogonality, including every matrix amplification. For each fixed finite \(r,N\), their boundedness for \(1<p<\infty\) follows already by their finite-rank Fourier coefficient expression and tracial H\"older's inequality.

Gonz\'alez-P\'erez, Lyu, Parcet, P\'erez-Garc\'ia, Wang and Zhao \cite[pp.~1--3]{GLPPWZ} ask for the uniform boundedness range on the full noncommutative \(L^p\) space. Their mixed-norm theorem gives the range \(3/2<p<3\) for a different norm based on the conditional expectation onto the radial subalgebra; the radial results of Kuhn and Bo\.zejko--Fendler, discussed there, do not give the full-space obstruction arbitrarily close to two. Gonz\'alez-P\'erez, Parcet, P\'erez-Garc\'ia and Wang \cite[Theorem B1, Remark 2.3]{GPPW} prove uniform completely bounded Schur bounds for the ordinary tree balls, and nonuniform Fourier bounds when \(|1/p-1/2|>1/6\). Their results for \(q>1\)-deformed word lengths concern a different symbol from the standard ball. Arhancet \cite[Remark 6.6]{Arh} expressly distinguishes his modulated-ball and smooth radial-cutoff estimates from the unmodulated ball problem. In particular a lower bound for a modulated symbol cannot by itself be transferred to the standard projection by an Abel summation argument with an order-\(N\) loss. Here we treat the standard balls directly by constructing both a matrix-valued test and a group-algebra test with oscillatory phases in the input functions.

\begin{theorem}\label{t-main}
For every \(r\ge2,\ 1<p<\infty\), with \(\gamma_p=|1/p-1/2|\), there are positive constants \(c_p,C_p\) independent of \(r\) such that, for all integer \(N\ge C_p\),
\[
         \|S_N\|_{p\to p}\ge c_p N^{\gamma_p/8},\qquad
         \|S_N\|_{\cb,p}\ge c_p N^{\gamma_p/3}.                  \tag{1.1}
\]
Consequently the ordinary and completely bounded uniform boundedness ranges both consist only of \(p=2\).
\end{theorem}
In particular, no enumeration of the group basis in nondecreasing word length is a Schauder basis on the full \(L^p(L\F_r)\) for \(p\ne2\), since the projections at the ends of the word-length levels are its partial sum operators. More quantitatively, for every \(0\le\beta<\gamma_p/8\), the uniform boundedness principle produces \(f\in L^p(L\F_r)\) with \(\sup_{N\ge1}N^{-\beta}\|S_N f\|_p=\infty\). The quantitative estimates in (1.1) are lower bounds; determination of the optimal exponents and comparison of the two growth orders are separate questions.

\medskip\noindent\textbf{Outline of the proof.}
It suffices by duality, interpolation and the subgroup inclusion to prove (1.1) for \(2<p\le4\) and rank two. Both bounds use Toeplitz matrices built from a time-dependent free product on two separated time sets. Section 2 establishes the variance law; Sections 3--4 construct the radial corner and circle factors and choose the parameters of the two tests. Section 5 proves a Toeplitz pairing inequality stable under integer shifts of the cutoff. Section 6 uses the circle parameters to prove the completely bounded estimate. Sections 7--8 use a two-sided free label map, concentration of truncated gap lengths and prefix-free coding to eliminate amplification. Section 9 assembles the ordinary lower bound and extends both estimates to all remaining exponents and ranks.

\section{A variance law for free products}
We establish two-sided norm estimates for a free product in terms of the summed modulus-squared variances; these will separate its norms on two time sets. In a finite von Neumann algebra with normalized trace, freeness means the trace of every product of centered elements from consecutively distinct free subalgebras vanishes.

\begin{lemma}\label{l-free}
If the bounded elements \(V_1,\ldots,V_n\) belong to free subalgebras, \(\tau(V_iV_i^*)=1,\ 0\le V_iV_i^*\le K1\) for a common \(K\ge1\), put \(v_i=\tau((V_iV_i^*-1)^2)\), \(S=\sum_i v_i\). Then for \(X=V_1\cdots V_n\),
\[
 \|X\|_2=1,\quad \|X\|_4^4=1+S,\qquad
 \|X\|_q\asymp_{q,K}(1+S)^{1/2-1/q}\quad(0<q\le4).
                                                               \tag{2.1}
\]
\end{lemma}
\begin{proof}
Let \(D\) be the positive square of the modulus of the current product (initially \(D=1\)). Upon adjoining \(V\), the new positive square \(V^*DV\) has the same spectral law as \(D^{1/2}BD^{1/2}\), \(B=VV^*\), since \(Y^*Y\) and \(YY^*\) have equal trace moments for \(Y=D^{1/2}V\). For \(H=B-1\), \(v=\tau H^2\), and any \(A,C\) in the preceding algebra,
\[
 \tau(AH)=0,\qquad \tau(AHCH)=v\tau(A)\tau(C).
\]
These follow by centering \(A,C\); freeness kills all terms containing a centered preceding factor. Thus the first moment stays one and the second increases by \(v\), proving the norm equalities.

We prove the nontrivial small-moment upper bound. For \(s>0\), put
\[
 R=(1+sD)^{-1},\quad T=sD^{1/2}HD^{1/2},\quad
 R_+=(1+sD+T)^{-1},\quad d(s)=1-\tau R .
\]
Since \(1+sD+T=1+sD^{1/2}BD^{1/2}\ge1\), the inverse is defined even for singular \(B\). Since \(B\le K1\) and \(K\ge1\), we have \(1+sD+T\le1+KsD\le K(1+sD)\), so \(R_+\ge K^{-1}R\) by order reversal for positive inverses. The resolvent identity
\(R_+=R-RTR+RTR_+TR\) follows by applying the first-order identity twice. The linear term has zero trace by centering and freeness. The quadratic term is \((TR)^*R_+(TR)\), so
\begin{align*}
 d(s)-d_+(s)&=\tau(R_+-R)\ge K^{-1}\tau(RTRTR)\\
 &=K^{-1}v\,\tau(sDR)\tau(sDR^2)
       =(v/K)d(s)\,s d'(s).
\end{align*}
The middle identity uses the two-centered-factor formula above and cyclicity of trace; \(d'(s)=\tau(D(1+sD)^{-2})\).
Fix \(a\in(0,1)\), \(\kappa_a=\sin(\pi a)/\pi\), and \(m=\tau D^a\). The spectral theorem and the elementary beta integral give
\(m=\kappa_a\int_0^\infty d(s)s^{-a}\,ds/s\), also at a spectral value zero by continuity. Since \(0\le d(s)\le\min(1,s)\) (the first moment is one), integration by parts on the difference inequality gives
\[
 m-m_+\ge (a\kappa_a v/(2K))
           \int_0^\infty d(s)^2s^{-a}\frac{ds}{s}.
\]
Indeed the integrand before integration by parts is \(d(s)d'(s)s^{-a}\), and the boundary \(d(s)^2s^{-a}\) vanishes at both zero and infinity. Both \(m,m_+\) are strictly positive since freeness gives \(\tau(D_+)=\tau(D)\tau(B)=1\). For \(b=((1-a)m/(2\kappa_a))^{1/(1-a)}\) the contribution from \(s\le b\) to \(m\) is at most \(m/2\), by \(d(s)\le s\). Cauchy--Schwarz on \([b,\infty)\), using \(\int_b^\infty s^{-a}\,ds/s=b^{-a}/a\), gives
\[
 \int_0^\infty d(s)^2s^{-a}\frac{ds}{s}
               \ge a b^a m^2/(4\kappa_a^2).
\]
Consequently \(m-m_+\ge c_{a,K} v m^{1+1/(1-a)}\). Convexity of the decreasing function \(u^{-1/(1-a)}\) means the increment of this function on replacing \(m\) by \(m_+\le m\) is at least \((1/(1-a))m^{-1-1/(1-a)}(m-m_+)\). Summing gives \(m^{-1/(1-a)}\ge1+c'_{a,K}S\), hence
\(\tau|X|^q\lesssim_{q,K}(1+S)^{q/2-1}\) for \(q=2a<2\).

For the reverse bound, scalar spectral-measure H\"older interpolates the \(q\)- and 4-norms to 2: with \(1/2=(1-t)/q+t/4\), \(1=\|X\|_2\le\|X\|_q^{1-t}\|X\|_4^t\). Substituting \(\|X\|_4=(1+S)^{1/4}\) yields the matching lower exponent \(1/2-1/q\). For \(2<p\le4\), interpolation of the second and fourth norms gives the upper bound and interpolation of the first and \(p\)-norms to 2 gives the lower bound: if \(1/2=\theta+(1-\theta)/p\), then \(1\le\|X\|_1^\theta\|X\|_p^{1-\theta}\) and \(\|X\|_1\lesssim_K(1+S)^{-1/2}\), yielding \(\|X\|_p\gtrsim_{p,K}(1+S)^{1/2-1/p}\). All interpolations reduce to scalar H\"older inequalities for the spectral probability measure of \(|X|\), also for \(0<q<1\).
\end{proof}

\section{Radial coordinates in a small-trace corner}
We need a radial-coordinate construction which preserves exact word information in the original group. Let \(E\) be a discrete group, let \(Q\in LE\) be a projection with \(\tau Q=1/k\) for \(k\ge2\), and freely adjoin \(u_1,\ldots,u_n\) generating a free group. In the corner \(Q\mathcal M Q\), \(\mathcal M=L(E*\F(u_1,\ldots,u_n))\), use normalized corner trace \(\tau_Q=k\tau\) and unit \(Q\). Set
\[
 s_i=\frac{k}{2\sqrt{2k-1}}Q(u_i+u_i^*)Q .
\]
We use the same notation for group elements and their canonical unitaries. Write \(\sigma=1/(2k-1)\) and \(U_m(\cos\theta)=\sin((m+1)\theta)/\sin\theta\) for the Chebyshev polynomials of the second kind, \(U_{-1}=0\).

\begin{lemma}\label{l-corner}
The \(s_i\) are freely independent in the corner, with law on \(x=\cos\theta\), \(0\le\theta\le\pi\), given by
\[
 d\mu_k(\theta)=\frac{2(1+\sigma)}{\pi}
             \frac{\sin^2\theta}{|1-\sigma e^{2i\theta}|^2}\,d\theta .
\]
The orthonormal polynomials are \(P_0=1\) and
\(P_m=(U_m-\sigma U_{m-2})/\sqrt{1+\sigma}\) for \(m\ge1\).
In the group Fourier expansion of \(P_m(s_i)\), each word has precisely \(m\) letters \(u_i^{\pm1}\), counting successive equal oriented letters individually. For a product \(\prod_iP_{m_i}(s_i)\) in the fixed order of indices, conditional on the words' \(u\)-letters and signs, the intermediate \(E\)-words (including initial and terminal gaps) are independent under the probability obtained by normalizing squared Fourier coefficients. Their laws are the squared coefficient laws of \(Q\) or \(Q-k^{-1}1\), the latter used exactly between inverse adjacent \(u_i\)-letters.
\end{lemma}
\begin{proof}
First work in \(\mathbb Z_k*\F(u_1,\ldots,u_n)\), with cyclic generator \(w\) and \(Q=k^{-1}\sum_{a=0}^{k-1}w^a\). The conjugates \(u_{i,a}=w^a u_iw^{-a}\) freely generate a subgroup of rank \(nk\): expanding a reduced conjugate word gives intervening cyclic powers \(w^{a'-a}\), with no cancellation of inverse adjacent \(u\)'s unless the two conjugate letters were already inverse. Hence any nontrivial reduced conjugate word remains nontrivial. The natural quotient to the cyclic factor is trivial on this subgroup, so its intersection with the nontrivial \(w\)-powers is empty.

Put \(S_i=\sum_a(u_{i,a}+u_{i,a}^*)/(2\sqrt{2k-1})\). Conjugation by \(w\) permutes the \(k\) letters and their inverses, so \(S_i\) commutes with \(Q\), and \(S_i Q=s_i\). Multiplication by \(Q\) on the algebra generated by the \(S_i\) preserves products and adjoints and sends its trace to \(\tau_Q\), since the mixed terms \(\tau(w^a X)\) vanish for \(a\ne0\) on the conjugate subgroup. The \(S_i\) are freely independent because they involve disjoint families of free letters.

Inside a rank-\(k\) free factor let \(H_m\) be the sum of group words of length \(m\). Counting the possible first letters gives \(H_1H_1=H_2+2k1\) and \(H_1H_m=H_{m+1}+(2k-1)H_{m-1}\) for \(m\ge2\), with \(H_0=1\). The recurrence of the Chebyshev polynomials then gives
\[
 P_m(S_i)=H_m/\sqrt{2k(2k-1)^{m-1}}\qquad(m\ge1).
\]
The recurrence verifies the initial \(m=1,2\) formulas as well and proves orthonormality because the support sizes are exactly \(2k(2k-1)^{m-1}\).

To check the measure, the absolutely convergent series
\[|1-\sigma e^{2i\theta}|^{-2}=(1-\sigma^2)^{-1}\sum_{\ell\in\mathbb Z}\sigma^{|\ell|}e^{2i\ell\theta}\]
gives \(\int U_{2j}\,d\mu_k=\sigma^j\) for \(j\ge0\) and the odd integrals zero. Indeed \(\sin\theta\sin((2j+1)\theta)\) is \([\cos(2j\theta)-\cos((2j+2)\theta)]/2\), and integration of cosines against the series gives the corresponding Fourier coefficients. At zero index this normalizes the measure; the displayed polynomial formulas then have zero integrals for every \(m\ge1\). They form a basis of polynomials, so the candidate measure has the same moments as \(S_i\); boundedness of \(S_i\) and compact support of the candidate measure give uniqueness of the moment law. 

For the exact expansion, fix a sequence \(\varepsilon_1,\ldots,\varepsilon_m\) of signs of the conjugate letters in \(H_m\). The first cyclic index has \(k\) choices. At two consecutive equal signs any difference of cyclic indices is allowed, giving \(kQ\) in the intervening gap; at opposite signs the difference must be nonzero to avoid an inverse letter, giving \(kQ-1\). Multiplying by \(Q\) at both ends therefore gives
\[
 P_m(s_i)=\frac{k^m}{\sqrt{2k(2k-1)^{m-1}}}
 \sum_{\varepsilon\in\{\pm1\}^m}
 Q u_i^{\varepsilon_1}Q_1u_i^{\varepsilon_2}\cdots
                     Q_{m-1}u_i^{\varepsilon_m}Q .
                                                               \tag{3.1}
\]
Here \(Q_j=Q-k^{-1}1_{\{\varepsilon_j\ne\varepsilon_{j+1}\}}1\) for \(1\le j<m\).
Here the case \(m=1\) uses no interior factor. Both this identity and the corner joint law depend only on joint star moments of the projection and free Haar unitaries. For arbitrary \(Q\) of trace \(1/k\) their moments agree with those in this cyclic model (projection moments determined by trace, jointly by freeness). Evaluating the squared \(L^2\) norm of the difference in (3.1) proves equality for arbitrary \(Q\), and all joint moments of \(s_i\) agree.

Multiply these identities in increasing \(i\), with zero-degree factors represented by \(Q\); the consecutive boundary \(Q\)'s collapse to one. When a gap is between inverses, \(\tau(Q-k^{-1}1)=0\), so the gap has no identity Fourier coefficient. At every other gap the identity term, if present, cannot cancel adjacent \(u\)-letters. Thus a reduced word uniquely recovers all \(u\)-letters, signs, multi-degrees and gaps, including empty gaps; the all-zero-degree case has only one gap \(Q\). In the group basis, coefficients for each fixed sign sequence are the common scalar times a product of the individual gap coefficients. Their squared magnitudes factor, so after normalization the gaps are independent of each other conditional on this sequence, with the declared two laws. For infinite Fourier supports, distinct reduced words give an isometric expansion in \(L^2\), and it equals the actual bounded product by expanding successively from the right, using continuity of left multiplication by each bounded factor. This proves the lemma.
\end{proof}

The corner construction is used for the ordinary lower bound. For the completely bounded bound, the circle factors below suffice.

\section{Time-separated free-product factors}
For a large integer \(M\), \(0<h\le10^{-2}\), \(\delta=h/M\), \(r_0=1-\delta\), define
\[
 I=[0,h],\quad t_j=h(3+(j-\tfrac12)/M),\quad
 J_j=[t_j-\kappa\delta,t_j+\kappa\delta],\quad J=\bigcup_{j=1}^M J_j ,
\]
where \(\kappa>0\) is a sufficiently small fixed constant. These intervals \(J_j\) are disjoint for \(\kappa<1/2\), \(|J|=2\kappa h\), and for \(s\in I,t\in J\), \(h\le t-s\le5h\).
Consider
\[
 A_\alpha(z)=\frac{r_0-e^{-i\alpha}z}{1-r_0 e^{-i\alpha}z}-1
 =-\delta-(1-r_0^2)\sum_{m\ge1}r_0^{m-1}e^{-im\alpha}z^m .
\]
For \(|z|=1\) its offset by one has modulus one (numerator and denominator have equal modulus). If \(D\) is the circle distance of the argument of \(z\) from \(\alpha\), the denominator satisfies \(|1-r_0e^{iD}|^2=\delta^2+2r_0(1-\cos D)\asymp\delta^2+D^2\); hence \(|A_\alpha(z)|\le C\delta/(\delta+D)\). Within angular distance \(2\kappa\delta\), \(A_\alpha(z)=-2+O(\kappa)\), by the formula for the ratio and \(|e^{iD}-1|\le D\). At fixed positive angular distance both the function and its angular derivative are \(O(\delta)\), by differentiating the quotient. Its normalized circle squared integral is exactly \(2\delta\), by the displayed geometric series:
\[
 \sum_{m\ge1} m |\widehat A_\alpha(m)|^2=1,\qquad
 \sum_{m\ge1}m^2|\widehat A_\alpha(m)|^2
                   =(1+r_0^2)/(1-r_0^2).
                                                               \tag{4.1}
\]
These follow from \(\sum_{m\ge1}mx^{m-1}=(1-x)^{-2}\) and \(\sum m^2 x^{m-1}=(1+x)/(1-x)^3\), respectively.

\subsection{The small corner factors}
Use \(h=1/M\) for sufficiently large \(M\), \(k\ge M^2\), and the probability \(\mu_k\) and polynomials above. For a fixed \(j\), write \(\alpha=t_j+\pi/2,\ \beta=t_j-\pi/2\) and \(F=A_\alpha+A_\beta=\sum_{m\ge0}c_m z^m\). Define
\[
 W_t=1+2\sum_{m\ge0} c_m e^{imt}P_m(\cos\theta),
                 \qquad V_t=W_t/\|W_t\|_2 .
\]
At any fixed \(M,k\) the series converges absolutely uniformly in \(\theta\), because \(P_m\) grows at most linearly in \(m\) on \([-1,1]\) and the coefficients decay geometrically. Orthogonality shows the squared normalization \(b=|1+2c_0|^2+4\sum_{m\ge1}|c_m|^2=1+O(\delta)\). In the expansion \(V_t=\sum_{m\ge0}e^{imt}f_m\), the \(f_m\) are orthogonal, \(\sum_m\|f_m\|_2^2=1\), and (4.1) gives
\[
 \sum_m m\|f_m\|_2^2\lesssim1,\qquad
 \sum_m m^2\|f_m\|_2^2\lesssim\delta^{-1}.                       \tag{4.2}
\]

For the variance \(v(t)=\int(|V_t|^2-1)^2\,d\mu_k\) we claim
\[
 \sup_{0\le t\le5h}\|V_t\|_\infty\lesssim1,\quad
 v(t)\lesssim M^{-4}\ (t\in I),\quad
 v(t)\gtrsim M^{-2}\ (t\in J_j).                                \tag{4.3}
\]
We verify (4.3) by approximating the factor by a sum of two waves. Replace \(P_m\) initially by \(U_m\); the resulting function \(W_t^0\), using the sine identity for \(U_m\), equals
\[
 W_t^0=1+(1-i\cot\theta)F(e^{i(t+\theta)})
             +(1+i\cot\theta)F(e^{i(t-\theta)}).
\]
The two useful waves are \(A=A_\alpha(e^{i(t+\theta)})\) and \(B=A_\beta(e^{i(t-\theta)})\), with \(Z_t^0=1+A+B\). In the central region \(|\theta-\pi/2|\le\pi/4\), the two waves with reversed signs of \(\theta\) are uniformly \(O(\delta)\), since their arguments stay a fixed distance from their peaks for \(h\le10^{-2}\). On \(|\theta-\pi/2|\le12h\), the cotangent factors have magnitude \(O(h)\) and therefore
\[
 |W_t^0-Z_t^0|\lesssim h(|A|+|B|)+\delta.
\]
On \(12h<|\theta-\pi/2|\le\pi/4\), we have \(|t-t_j|\le4h\) since \(t_j\in(3h,4h)\), \(0\le t\le5h\). Each useful wave is at angular distance at least \(|\theta-\pi/2|-4h\ge(2/3)|\theta-\pi/2|\) from its peak. Since \(|\cot\theta|\lesssim|\theta-\pi/2|\), the bound on each wave yields \(|\cot\theta|(|A|+|B|)=O(\delta)\). Near the endpoints \(0,\pi\), all the waves stay a fixed angular distance from the peaks. Their derivatives in the circle argument are \(O(\delta)\), so \(F(e^{i(t+\theta)})-F(e^{i(t-\theta)})\) is \(O(\delta\min(\theta,\pi-\theta))\) using periodicity. This cancels the possible cotangent singularity. Hence \(W_t^0\) is uniformly bounded, and the squared error is
\[
 \|W_t^0-Z_t^0\|_2^2\lesssim h^2\delta+\delta^2 .
\]
Here the law \(\mu_k\) has uniformly bounded density in \(\theta\), and each circle wave has squared integral \(O(\delta)\).

Since \(P_0=U_0=1\), only \(m\ge1\) enter the replacement. Using \(U_m-U_{m-2}=2\cos(m\theta)\) gives
\[
 \begin{aligned}
 W_t-W_t^0
 &=\left(\frac{1-\sigma}{\sqrt{1+\sigma}}-1\right)(W_t^0-1-2c_0)\\
 &\quad+\frac{2\sigma}{\sqrt{1+\sigma}}
 \bigl(F(e^{i(t+\theta)})+F(e^{i(t-\theta)})-2c_0\bigr).
 \end{aligned}
\]
Indeed the zero-degree coefficient is \(2c_0=-4\delta\), removed in both series. These functions and the constant term are uniformly bounded, and \(\sigma=(2k-1)^{-1}=O(k^{-1})\), so \(\|W_t-W_t^0\|_\infty\lesssim k^{-1}\). Normalizing \(b^{1/2}=1+O(\delta)\) preserves the uniform bound and gives \(\|V_t-Z_t^0\|_2^2\lesssim h^2\delta+\delta^2+k^{-2}\lesssim M^{-4}\).

Since \(|1+A|=|1+B|=1\), expansion of \(|1+A+B|^2\) yields the exact identity
\[
                 |Z_t^0|^2-1=2\Re(A\overline B).               \tag{4.4}
\]
For \(t\in I\), the positions of the useful peaks in \(\theta\) are \(\pi/2+(t_j-t)\) and \(\pi/2-(t_j-t)\). Their separation is at least \(4h\); thus at every angle at least one wave is \(O(\delta/h)\), and the other's integral squared is \(O(\delta)\). Equation (4.4) gives \(\||Z_t^0|^2-1\|_2^2\lesssim\delta^3/h^2=M^{-4}\); the boundedness and error estimates transfer this to \(V_t\). If \(t\in J_j\) and \(|\theta-\pi/2|\le \kappa\delta\), both useful waves are \(-2+O(\kappa)\); the uniform pointwise error near the center and the normalization give \(V_t=-3+O(\kappa+h+1/k)\). For fixed small \(\kappa\) and large \(M\), \((|V_t|^2-1)^2\) is bounded below by a positive constant there. The density \(\mu_k\) is bounded below on that fixed central neighborhood, so the interval contributes at least \(c\delta=cM^{-2}\), proving (4.3).

\subsection{Circle factors}
For the second construction use fixed \(h=10^{-2}\) and a Haar unitary \(a\). Put
\[
 W_t=1+A_{t_j}(e^{it}a)+A_{t_j}(e^{it}a^*),\qquad V_t=W_t/\|W_t\|_2
\]
in its abelian algebra. The positive time degree \(m\ge1\) corresponds to the two Fourier modes \(a^{\pm m}\), which are orthogonal, and the zero degree is the combined constant. Orthogonality gives the exact squared normalization
\[
 b=(1-2\delta)^2+2(1-r_0^2)=1+2\delta^2.
\]
Thus (4.2) holds, and the uniform bound follows from that for \(A_\alpha\). In this case \(W_t\) already equals the two-wave sum \(1+A+B\). Its peaks as a function of the angle of \(a\) are at \(t_j-t\) and \(t-t_j\). By (4.4) and the separation estimate the unnormalized variance on \(I\) is \(O(\delta^3/h^2)=O(M^{-3})\). To ensure normalization does not produce an overly large error, note \(b-1=\E(|W_t|^2-1)\) and so
\[
 \E(|V_t|^2-1)^2
      =b^{-2}\Var(|W_t|^2)\le b^{-2}\E(|W_t|^2-1)^2 .
\]
This yields the sharper variance \(O(M^{-3})\). On \(t\in J_j\), both waves are \(-2+O(\kappa)\) whenever the angle of \(a\) lies within \(\kappa\delta\) of zero; hence \(V_t=-3+O(\kappa+\delta)\) there. This gives
\[
 v(t)\lesssim M^{-3}\ (t\in I),\qquad
 v(t)\gtrsim M^{-1}\ (t\in J_j).                                \tag{4.5}
\]

\subsection{Consequences for free products}
Take \(2<p\le4,\ q=p/(p-1)\), and use independent free copies for every repeated factor. In the corner case choose \(h=M^{-1}\), \(n=M^4\) and \(M^3\) copies from each of the \(M\) classes. In the circle case choose \(h=10^{-2}\), \(n=M^3\) with \(M^2\) copies of each class. In both cases let \(k=\lceil A_0M^3\rceil\), with \(A_0\) sufficiently large. The parameters are
\[
\begin{array}{c|ccc}
 &h&n&\text{copies per class}\\ \hline
 \text{Corner (ordinary)}&M^{-1}&M^4&M^3\\
 \text{Circle (completely bounded)}&10^{-2}&M^3&M^2
\end{array}
\]
In the corner case \(k\) is both the inverse trace and the Toeplitz dimension; in the circle case it is solely the Toeplitz dimension. Denote the chosen factors by \(V_{\nu,t},\ 1\le\nu\le n\), and let \(X(t)=V_{1,t}\cdots V_{n,t}\). By (4.3), (4.5) the sum of their variances is bounded on \(I\) and at least \(cM\) on \(J\): at a point of \(J_j\) all copies of its \(j\)-th class have the large variance. Lemma~\ref{l-free} then gives
\[
 \|X(t)\|_2=1,\qquad
 \sup_{t\in I}\|X(t)\|_p\lesssim_p1,\qquad
 \sup_{t\in J}\|X(t)\|_q\lesssim_p M^{-\gamma_p}.                 \tag{4.6}
\]
The last exponent equals \(1/2-1/q=-(1/2-1/p)=-\gamma_p\). As scalar phases and right multiplication by a unitary preserve these norms, they will be freely used in defining the time functions for the matrix test.

\section{A Toeplitz test with an integer error in the cutoff}
\begin{lemma}\label{l-toep}
Suppose a normalized finite tracial algebra has an orthogonal \(L^2\) expansion \(Z_t=\sum_\omega e^{ir_\omega t}X_\omega\), \(r_\omega\in\mathbb Z\), with \(w_\omega=\|X_\omega\|_2^2,\ \sum_\omega w_\omega=1\). Equip \(\mathbb T=[0,2\pi)\) with normalized Haar measure \(dt/(2\pi)\) and matrices with \(\tr_k\otimes\tau\). The integer \(r_\omega\) is the phase degree. Use the sets \(I,J\) above and \(k\ge1\), and put
\[
 x_{ij}=\int_I e^{-i(i-j)s}Z_s\,\frac{ds}{2\pi},\qquad
 y_{ij}=\int_J e^{-i(i-j)t}Z_t\,\frac{dt}{2\pi}
                 \quad(1\le i,j\le k).
\]
Then with normalized \(\tr_k\), for every \(1\le p\le\infty\) for which the right sides are finite,
\[
 \|x\|_p\le\|1_I Z\|_{L^p(\mathbb T\bar\otimes\mathcal A)},\qquad
 \|y\|_p\le\|1_J Z\|_{L^p(\mathbb T\bar\otimes\mathcal A)} .
                                                               \tag{5.1}
\]
Let \(T\) be the entrywise coefficient selector that in entry \((i,j)\) retains \(X_\omega\) precisely when \(i-j\ge r_\omega+a_\omega\), where \(a_\omega\) is an integer independent of \(i,j\). If \(kh\) is sufficiently large and except for total weight at most \(\eta\) one has \(|r_\omega|\le k/4,\ h|a_\omega|\le\eta\), for sufficiently small absolute \(\eta>0\), then the pairing after selection satisfies
\[
                    \Im(\tr_k\otimes\tau)(y^*T x)\ge c h       \tag{5.2}
\]
with a fixed positive constant determined by the proportions \(|I|/h,|J|/h\). The conclusion also holds after an isometric \(L^2\) refinement into orthogonal words \(X_{\omega,\alpha}\), with \(\sum_\alpha\|X_{\omega,\alpha}\|_2^2=w_\omega\), the same phase degree \(r_\omega\), and individual integer shifts \(a_{\omega,\alpha}\) independent of \((i,j)\) satisfying the same good-weight hypothesis.
\end{lemma}
\begin{proof}
The map from \(Z\) to its Toeplitz matrix is compression of multiplication by \(Z\) on the circle to the span of \(k\) exponentials, with the other algebra tensored in. It is unital completely positive, and preserves normalized trace because each diagonal entry equals the circle average. Hence it is an \(L^\infty\) contraction, and trace preservation and the contractivity of its adjoint unital positive map give the \(L^1\) contraction by duality. Interpolation in noncommutative \(L^p\) gives (5.1). The same construction restricted to \(I\) or \(J\) produces precisely the two matrices.

For the pairing expand the coefficients in \(L^2\) and combine the two exponentials. In \(\langle T x,y\rangle=(\tr_k\otimes\tau)(y^*T x)\), the normalized multiplicity of the difference \(i-j=b\) is \(W(b)=(1-|b|/k)_+\). With \(u=t-s\) and \(\ell=i-j-r_\omega\), the kernel for a coefficient of weight \(w_\omega\) is consequently
\[
 K_{r,a}(u)=\sum_{\ell\ge a} W(r+\ell)e^{i\ell u}
 =\frac{W(r+a)e^{iau}}{1-e^{iu}}
       +O\left(\frac1{k|1-e^{iu}|^2}\right).                    \tag{5.3}
\]
For exact summation by parts define \(\Delta_\ell=W(r+\ell)-W(r+\ell-1)\) for \(\ell>a\). Then
\[
 (1-e^{iu})K_{r,a}(u)=W(r+a)e^{iau}+\sum_{\ell>a}\Delta_\ell e^{i\ell u}.
\]
Multiplying the last series by \(1-e^{iu}\) bounds it by
\[
 |\Delta_{a+1}|+\sum_{\ell>a}|\Delta_{\ell+1}-\Delta_\ell|\le6/k.
\]
The slopes are \(0,\pm1/k\), with changes only at the three corners of the triangle, contributing total variation at most \(4/k\); the initial term contributes at most \(1/k\). This proves (5.3), also when the retained range misses the triangle.

Now \(h\le u\le5h\le0.05\). For every term, \(|K_{r,a}(u)|\le C/h\) when \(kh\) is large. On good terms, \(|r|\le k/4,\ |a|\le\eta/h\) imply \(W(r+a)\ge1/2\) for \(kh\ge4\eta\); also \(|au|\le5\eta\). The identity \((1-e^{iu})^{-1}=1/2+(i/2)\cot(u/2)\) shows that the imaginary part of the leading term of (5.3) is at least \(c/h\) for small \(\eta\). The error is \(O(1/(kh^2))\), smaller by making \(kh\) large. Weighted averaging over all terms loses at most \(C\eta/h\) from bad terms. Choose \(\eta\) sufficiently small to retain a positive constant times \(1/h\). Integrating the kernel against \(ds\,dt/(2\pi)^2\) on \(I\times J\) gives (5.2). For countably many orthogonal coefficients, the uniform kernel bound and their summable weights justify passage to the limit. An \(L^2\)-isometric refinement preserves the coefficient masses in the same sums, establishing the claimed pairing refinement using \(L^2\)-orthogonality.
\end{proof}

Combining (4.6) and (5.1) for \(Z_t\) obtained from \(X(t)\) by unitary or scalar phase factors gives the test bounds
\[
 \|x\|_p\lesssim_p h^{1/p},\qquad
 \|y\|_q\lesssim_p h^{1/q}M^{-\gamma_p}.                         \tag{5.4}
\]
Section 6 realizes the exact cutoff with zero shifts; Sections 7--9 realize it in the ordinary group algebra with small shifts.

\section{The completely bounded lower bound}
\begin{proposition}\label{cbprop}
For \(2<p\le4\) and rank two, \(\|S_N\|_{\cb,p}\ge c_pN^{\gamma_p/3}\) for all sufficiently large integer \(N\).
\end{proposition}
\begin{proof}
Take the circle parameters in Section 4 and work within the actual \(\F_2=\langle a,b\rangle\). The elements \(b^{\nu-1}a b^{1-\nu}\), \(1\le\nu\le n\), freely generate a subgroup: expanding a reduced word in them gives a nonzero \(b\)-power between successive different indices; consecutive same-index powers can be combined unless inverse, which a reduced word excludes. Thus the circle factors in these unitary coordinates are free with the required laws. Set
\[
                        Z_t=e^{int}X(t)b^n .
\]
Expanding the factors in Fourier series of their individual conjugate letters, every resulting word has the form
\[
                   a^{\ell_1}b\,a^{\ell_2}b\cdots a^{\ell_n}b,
                      \qquad \ell_\nu\in\mathbb Z .
\]
Indeed between the conjugate coefficients the powers of \(b\) differ by one, and the final \(b^n\) makes the last gap also one. The positive \(b\)-letters cannot cancel; even if successive \(b\)'s combine when an \(\ell_\nu\) vanishes, reading the \(n\) individual positive \(b\)-letters recovers all \(\ell_\nu\), including zeros. Thus these words are distinct and their true length and time phase degree both equal \(d=n+\sum_\nu|\ell_\nu|\). Their squared Fourier masses sum to one (\(\|X(t)\|_2=1\)) and are products of the one-factor squared coefficients. From (4.2), \(\E d\lesssim n=M^3\). Choose \(A_0\) large enough that \(k=\lceil A_0M^3\rceil\) implies \(\Pr(d>k/4)\le\eta\), by Markov. These are the good degree conditions of Lemma~\ref{l-toep} with \(r_\omega=d,\ a_\omega=0\). As \(kh\to\infty\), its pairing is bounded below by \(ch\).

For an arbitrary \(N\ge k+1\), replace the two matrices by
\[
 \tilde x=\operatorname{diag}(b^{N-i})_{i=1}^k\ x\
                  \operatorname{diag}(b^j)_{j=1}^k,\qquad
 \tilde y=\operatorname{diag}(b^{N-i})_{i=1}^k\ y\
                  \operatorname{diag}(b^j)_{j=1}^k .
\]
These are left and right multiplications by unitaries and leave all norms unchanged. Every word in position \((i,j)\) now has length exactly \(N-i+j+d\), since all boundary \(b\)'s are positive and the underlying word consists of \(a\)-powers separated by positive \(b\)'s. Thus the standard \(N\)-ball selector in this entry is exactly \(i-j\ge d\). Multiplication by the two boundary unitaries is injective on the Fourier basis in each entry; their cancellation in the trace pairing gives precisely the selection of Lemma~\ref{l-toep}. In particular
\[
 |(\tr_k\otimes\tau)(\tilde y^*(\operatorname{id}_{M_k}\otimes S_N)
                           \tilde x)|\ge ch .
\]
By trace H\"older and (5.4) the amplification norm is at least \(c_p M^{\gamma_p}\). For every sufficiently large \(N\), choosing \(M=\lfloor c N^{1/3}\rfloor\) with sufficiently small fixed \(c>0\) ensures \(k+1\le N\) and \(M\gtrsim N^{1/3}\). This proves the completely bounded estimate for every sufficiently large integer \(N\).
\end{proof}

\section{Realizing a matrix test inside the ordinary group algebra}
The ordinary lower bound needs two further ingredients: a norm-controlled way to add row and column labels without retaining the matrix algebra, and a length-preserving-in-probability coding into the two-generator group.

\subsection{A two-sided free label map}
\begin{lemma}\label{labmap}
Let \(Q\) have trace \(1/k\) in a tracial algebra \(\mathcal M\), and let \(a_i,b_j\), \(1\le i,j\le k\), be two families of free Haar unitaries, freely adjoined to \(\mathcal M\). On matrices in the corner \(\mathcal A=Q\mathcal M Q\) define
\[
                       \mathcal J x=\sum_{i,j} a_i x_{ij} b_j .
\]
Then \(\mathcal J\) is a normalized-\(L^2\) isometry from \(M_k(\mathcal A)\) into the enlarged algebra and \(\|\mathcal J x\|_p\le4\|x\|_p\) for all \(1\le p\le\infty\), uniformly in \(k\).
\end{lemma}
\begin{proof}
For the first statement expand the inner product. By freeness of the row and column labels, terms with different \((i,j)\) vanish and the others give \(\sum_{ij}\tau(x_{ij}^*x_{ij})=(\tr_k\otimes\tau_Q)(x^*x)\). In the group-algebra instance this is also immediate from orthogonality of the labelled Fourier words. 

For the second, use \(R=[a_iQ]_i\) as a row and \(C=[Qb_j]_j\) as a column. Then \(\mathcal J x=RxC\), and \(RR^*=\sum_i a_i Q a_i^*\), \(C^*C=\sum_j b_j^*Qb_j\) are each sums of \(k\) free projections of trace \(1/k\). Freeness follows by replacing each conjugated projection by its centered copy and expanding an alternating product; between successive distinct labels the group words \(a_i^*a_j\) (or \(b_i b_j^*\)) are nontrivial centered unitaries, and the original centered corner element alternates with them, giving zero trace.

For such projections \(Q_i\), let \(P_i\) be the orthogonal projection in the trace Hilbert space of their generated free product onto reduced vectors whose first centered letter comes from its \(i\)-th factor. The \(P_i\)'s are pairwise orthogonal. For any vector supported outside \(P_i\), \(Q_i-1/k\) acting by left multiplication creates an initial \(i\)-letter orthogonal to that vector. Since \(Q_i^2=Q_i\), this implies
\[
 \|Q_i(1-P_i)\xi\|_2^2
   =\langle Q_i(1-P_i)\xi,(1-P_i)\xi\rangle
   =k^{-1}\|(1-P_i)\xi\|_2^2.
\]
By the squared triangle inequality and the projection norm at most one,
\[
 \sum_i\|Q_i\xi\|_2^2\le
 2\sum_i\|P_i\xi\|_2^2+\tfrac2k\sum_i\|(1-P_i)\xi\|_2^2
 \le4\|\xi\|_2^2.
\]
Faithfulness of the trace representation on the generated algebra gives \(\|\sum_i Q_i\|\le4\), hence \(\|R\|,\|C\|\le2\). With \(\operatorname{Tr}_k\otimes\tau\), the \(L^p\) norm of \(x\) equals its norm for \(\tr_k\otimes\tau_Q\), because its entries are in the corner and \(\tau_Q=k\tau\). The single-entry output norm equals that of the enlarged algebra. Applying the \(L^p\) ideal inequality for the row and column, embedded into square matrix corners, yields \(\|\mathcal J x\|_p\le4\|x\|_p\), with no factor depending on size. \end{proof}
Section 9 pairs the projected labelled test with \(\mathcal J y\).

\subsection{Small projections and a uniform length center}
Now take \(E=\F_2\) as the base group in Lemma~\ref{l-corner}. In its radial algebra let \(Q\) be the spectral projection corresponding to \(0\le\theta\le\theta_0\) for the normalized adjacency coordinate with law \(\mu_2\), choosing \(\theta_0\) by \(\mu_2([0,\theta_0])=1/k\). Existence and uniqueness follow from the continuous positive interior density; near zero it is comparable to \(\theta^2\), so \(\theta_0\asymp k^{-1/3}\) for large \(k\) (enlarge constants for the remaining finitely many values of \(k\)). Let \(\nu,\nu^\circ\) be the probability distributions on \(E\) given by normalized squared Fourier coefficients of \(Q,Q-k^{-1}1\), respectively. 
\begin{lemma}[Gap lengths]\label{gaplen}
For any nonnegative length-like function \(\ell(g)\le C_0|g|\) with \(\ell(e)=0\), we have
\[
 \Pr_{\nu}(\ell>T)+\Pr_{\nu^\circ}(\ell>T)
                  \lesssim_{C_0}\min(1,k^{1/3}/T) \qquad(T>0).
                                                               \tag{7.1}
\]
Moreover, for every fixed \(\varepsilon>0\), \(n\ge2\) and \(D\le C_1 n\) independent draws from either law, the common center and concentration estimate (7.3) hold.
\end{lemma}
\begin{proof}
In fact the full squared mass of \(Q\) at word length \(m\ge1\) equals \(|\int_0^{\theta_0}P_m\,d\mu_2|^2\), by the orthonormal radial sphere sums. From the law of Lemma~\ref{l-corner}, with \(\sigma=1/3\), the integral is a constant multiple of
\[
 \int_0^{\theta_0}\frac{\sin\theta}{|1-\tfrac13e^{2i\theta}|^2}
       \big[\sin((m+1)\theta)-\tfrac13\sin((m-1)\theta)\big]\,d\theta .
\]
The prefactor vanishes at zero and has uniformly bounded derivative. Integration by parts bounds this integral by \(C\theta_0/m\), also for \(m=1\) where the second sine is identically zero. Summing squares for \(m>R\) gives \(C\theta_0^2/R\) for \(R\ge1\); dividing by the total masses \(\tau(Q)=1/k\) and \(\tau((Q-k^{-1}1)^2)=(1-1/k)/k\) gives (7.1). The nonidentity Fourier coefficients of the two projections agree, and therefore
\[
                     \nu^\circ(g)=\nu(g)/(1-1/k)\quad(g\ne e).
                                                               \tag{7.2}
\]

We need a common center for sums of many independent gap lengths, allowing arbitrary choices of the two distributions for each summand. For fixed \(\varepsilon>0\) and \(n\ge2\), choose \(T=A_{\varepsilon,C_0,C_1}n k^{1/3}\), with the constant sufficiently large. For any \(D\le C_1 n\) independent \(g_1,\ldots,g_D\) drawn from either of the two laws, (7.1) and the union bound give
\[
 \Pr(\max_{i\le D}\ell(g_i)>T)\le C_{C_0}Dk^{1/3}/T
 \le C_{C_0}C_1/A_{\varepsilon,C_0,C_1}\le\varepsilon/2.
\] Define
\(\mu=\E_\nu\min(\ell,T)\lesssim_{\varepsilon,C_0,C_1} k^{1/3}\log(2n)\)
by integrating (7.1). For either law the second moment of the truncated length is at most \(C k^{1/3}T\), by integrating \(2t\) times its tail. By (7.2) the mean shift from switching to \(\nu^\circ\) is \(\mu/(k-1)\), since \(\ell(e)=0\). Chebyshev and independence give deviation from the sum of the individual truncated means at most \(C_{\varepsilon,C_0,C_1} n k^{1/3}\) outside probability \(\varepsilon/2\), because its variance is at most \(C D k^{1/3}T\). Combining both exceptions with the mean shifts gives
\[
 \Pr\left\{\left|\sum_{l=1}^D\ell(g_l)-D\mu\right|
       > C_{\varepsilon,C_0,C_1} n k^{1/3}
                        (1+\log(2n)/k)\right\}\le\varepsilon .   \tag{7.3}
\]
The center is the same for every sequence of choices and every such \(D\). Its definition uses only the truncated expectation.
\end{proof}

\section{An actual ball cutoff on labelled words}
We give a group embedding with a common length threshold, enabling the ordinary norm bound for all large radii. Take \(n=M^4,\ k=\lceil A_0M^3\rceil,\ h=1/M\). In the base group \(E*\F(u_1,\ldots,u_n)*\F(a_1,\ldots,a_k,b_1,\ldots,b_k)\), consider words
\[
            a_i\, g_0 u_{\nu_1}^{\varepsilon_1} g_1\cdots
                         u_{\nu_d}^{\varepsilon_d}g_d\, b_j,
                        \qquad g_l\in E.                         \tag{8.1}
\]
The intermediate words ensure that adjacent inverse \(u\)'s have a nonidentity gap, as in (3.1); zero \(d\) is allowed. Let the probability of an intermediate word be obtained by first choosing \(d\), its \(u\) indices and signs, and then independently the \(d+1\) gap words via \(\nu\) or \(\nu^\circ\), with the specified rule at inverse letters. Let \(c\) be an integer \(0\le c\le C_1 n\) and suppose \(\Pr(|d-c|>k/4)\le\eta/2\). 
\begin{proposition}[Prefix-free length coding]\label{codeprop}
For the word distribution and integer \(c\) just specified, for every sufficiently large \(M\) and every integer \(N\ge C_{\eta,A_0,C_1} M^8\), we construct a faithful embedding \(\iota\) into \(\F_2\) with the following property: \(S_N\) on the embedded word (8.1) selects precisely
\[
             i-j\ge d-c+\alpha_g,\qquad
             \alpha_g\in\mathbb Z\ \text{independent of }i,j,            \tag{8.2}
\]
and except on probability \(\le\eta\), \(|d-c|\le k/4\), \(h|\alpha_g|\le\eta\).
\end{proposition}
\begin{proof}

For the explicit construction use letters \(x,y\) of the target \(\F_2\). Assign categories \(v=0,1\) to the two base generators of \(E\), giving codes \(xy,yxy\), and \(v=2,3,4\) to the \(u\)-family, rows \(\{a_i\}\) and columns \(\{b_j\}\), respectively. For each generator \(\xi\) define the positive prefix code \(p_\xi=y^v x W_\xi y\); the two \(E\)-letters have empty \(W_\xi\), while within each other family choose distinct binary positive words \(W_\xi\) of the common length \(\lceil\log_2(n+2k)\rceil\). Codes are pairwise prefix-free: different categories diverge at the first differing \(x\) versus \(y\); same category codes have equal length and are distinct. Let
\[
 \iota(\xi)=p_\xi x^{e_\xi}p_\xi^{-1},\qquad
 \begin{cases}
 e_\xi=1 &(\xi\text{ an }E\text{ generator}),\\
 e_{u_\ell}=L,\\
 e_{a_i}=L(k+1-i),\\
 e_{b_j}=Lj
 \end{cases}                                                     \tag{8.3}
\]
for a positive integer \(L\) to be chosen. Adjacent different letters have a reduced transition \(p_\xi^{-1}p_{\xi'}\) beginning with \(y^{-1}\) and ending with \(y\): cancellation deletes their common prefix, leaving each last letter \(y\) in its respective remaining segment by prefix-freeness. Consequently neither terminal nor initial central \(x\)-power cancels with this transition. Consecutive occurrences of the same generator within a reduced word are oriented alike, so their central powers add. Every reduced nonempty base word retains a nonzero central power and is mapped to a nonidentity element. This proves injectivity, and preservation of the group trace and all \(L^p\) norms follows from the induced trace-preserving von Neumann algebra inclusion.

Let \(\ell(g)\) be \(|\iota(g)|\) for isolated \(g\in E\); its lengths are independent of \(L\), because the \(E\)-exponents in (8.3) are one and their code lengths are fixed. They obey \(\ell(g)\le C_0|g|\) by the word triangle inequality and \(\ell(e)=0\). From (8.3) the total length of the encoded word (8.1) is exactly
\[
 L(k+1-i+j+d)+H,\qquad
 \left|H-\sum_{l=0}^d\ell(g_l)\right|
       \le C(d+2)\log(2n+2k),                                  \tag{8.4}
\]
where \(H\) is independent of \(L,i,j\). To see this, the central power contributions of the row, column and \(u\)-letters are the first term, including any same-orientation mergers, and every different-code transition retains these powers. Joining the isolated gap encodings removes at most a constant multiple of their boundary code lengths per junction; the \(u\) and marker code lengths themselves total at most \(C(d+2)\log(2n+2k)\). All changes are transitions involving the code portions only. In particular transitions incident to the row and column markers involve different categories from the adjacent middle word (or from each other if the middle word is empty). The common prefix for different categories consists of exactly the lesser number of initial \(y\)'s, independent of marker label, and the marker code lengths within one category are fixed. Thus \(H\) is independent of the row and column label, as required for the Toeplitz pairing. For \(d=0\) and \(g_0=e\) the same formula holds with \(H=2|p_{a_i}|+2|p_{b_j}|-6\), since both outer code segments remain and the interior transition cancels exactly three pairs of initial \(y\)-letters. In all cases the central coefficient is determined by the number of \(u\)-letters.

Restrict to the event \(|d-c|\le k/4\); then the number \(d+1\le C_2n\). Condition on all non-gap data and apply (7.3) with error probability \(\eta/2\) and the isolated length \(\ell\). Because the same center \(\mu\) works for all permissible gap distributions and lengths, after removing total probability at most \(\eta\), we have
\[
                    |H-(c+1)\mu|\le C'_{\eta,A_0,C_1}M^5 .     \tag{8.5}
\]
Indeed \(nk^{1/3}\asymp_{A_0}M^5\), the multiplicative correction \(1+\log(2n)/k\) is bounded, \(|d-c|\mu\lesssim_{\eta,A_0} M^4\log(2M)\), and the stitching error in (8.4) is \(O_{A_0,C_1}(M^4\log(2M))\). The center itself is \(O_{\eta,A_0,C_1}(M^5\log(2M))\).

For any integer \(N\ge C_{\eta,A_0,C_1}M^8\) define
\[
 L=\left\lfloor\frac{N-(c+1)\mu}{k+1+c}\right\rfloor,\qquad
 \alpha_g=\left\lceil\frac{H+L(k+1+c)-N}{L}\right\rceil .
\]
For sufficiently large \(M\), increasing \(C_{\eta,A_0,C_1}\) ensures that \(L\) is at least an arbitrarily prescribed constant times \(M^4\); the subtracted center is smaller than \(N\) and the denominator is \(O(M^4)\). Equation (8.4) gives equivalence of actual length \(\le N\) and the integer inequality (8.2), exactly for all words including the exceptions. On the good event (8.5), use the rounding error less than \(k+1+c\) in the numerator to obtain
\[
 h|\alpha_g|\le M^{-1}\left(1+
      \frac{C'_{\eta,A_0,C_1}M^5+k+1+c}{L}\right)\le\eta
\]
by increasing the fixed bound on \(N/M^8\), and then \(M\). This proves the coding claim for every allowed radius and the shift is independent of the row and column.
\end{proof}

\section{Ordinary ball projection lower bound}
\begin{proposition}\label{ordprop}
For rank two and \(2<p\le4\), \(\|S_N\|_{p\to p}\ge c_p N^{\gamma_p/8}\) at every sufficiently large integer \(N\).
\end{proposition}
\begin{proof}
Take the first group of parameters of Section 4, so \(h=M^{-1},n=M^4,k=\lceil A_0 M^3\rceil\), and \(Q\) is the small spectral projection of trace \(1/k\) in the base \(E=\F_2\) just constructed. In the corner of \(L(E*\F(u_1,\ldots,u_n))\), use the radial coordinates \(s_\nu\) of Lemma~\ref{l-corner}, and the \(n\) free factors of Section 4 (one class copied \(M^3\) times). Each factor has expansion
\[
 V_{\nu,t}(s_\nu)=\sum_{m\ge0}d_{\nu,m}e^{imt}P_m(s_\nu),\qquad
                    \sum_m|d_{\nu,m}|^2=1 .
\]
The products \(\prod_\nu P_{m_\nu}(s_\nu)\) are orthonormal in the normalized corner trace: applying freeness to the centered difference of the innermost adjacent product and its scalar trace, or the explicit reduced-word expansion of Lemma~\ref{l-corner}, gives its squared norm and orthogonality for distinct multi-degrees. One can see the trace factorization directly via the free product Hilbert space: nonzero-degree polynomials are centered, and distinct index-patterns give orthogonal reduced-word subspaces; in one pattern, the inner product is the product of the individual polynomial inner products. Zero-degree factors are the corner unit and are omitted in that pattern.

Consequently the normalized squared masses in the expansion of \(X(t)\) are products of the laws \(|d_{\nu,m}|^2\); the degree variables \(m_\nu\) are independent under this distribution. For \(d=\sum_\nu m_\nu\), choose \(c\) the nearest integer to \(\E d\). By (4.2),
\[
                \E d\lesssim n,\qquad
                \operatorname{Var}(d)\lesssim nM^2=M^6 .
\]
With \(A_0\) sufficiently large after fixing \(\eta\), Chebyshev gives \(\Pr(|d-c|>k/4)\le\eta/2\), for large \(M\), because \(k\asymp_{A_0}M^3\) and \(|c-\E d|\le1/2\). In particular \(0\le c\le C_1 n\) for a fixed \(C_1\). Set \(Z_t=e^{-ict}X(t)\). Each unlabelled Fourier word in the actual group expansion then has phase degree \(r=d-c\): the number \(d\) of \(u\)-letters is exactly the sum of multi-degrees by Lemma~\ref{l-corner}. Conditional on the multi-degrees and signs, the \(d+1\) gap laws are independently the two small-trace laws of Section 7, with the centered law at inverse adjacencies. This is exactly the word distribution required in Section 8.

Build \(x,y\) by Lemma~\ref{l-toep}. Norm estimates (5.4) apply by (4.6). Now map these matrices with \(\mathcal J\) and with the embedding of Section 8, for any \(N\ge C_{\eta,A_0,C_1}M^8\), into \(L\F_2\). The norm of each image is at most four times the original matrix norm. To verify the coefficient weights, expand the bounded operator \(X(0)=\sum_g z_g\lambda_g\) in the full group algebra. Its corner squared norm is one, so its word weights \(w_g=k|z_g|^2\) sum to one. The Toeplitz coefficient at \((i,j)\) of a word \(g\) in \(x\) is \(z_g\int_I e^{i(r_g-(i-j))s}ds/(2\pi)\), and similarly in \(y\). Its contribution to their normalized matrix pairing has weight \(w_g/k=|z_g|^2\) per entry. In the group-algebra pairing of their labelled images the coefficient weight is also \(|z_g|^2\) for each entry, because labelled words are distinct in the group basis and the embedding is injective. Thus the normalized \(L^2\) coefficient weights agree entry by entry, as required in Lemma~\ref{l-toep}. The labels and embedding only change lengths; the selector (8.2) is \(i-j\ge r_g+\alpha_g\). Equation (8.5) and the rounding estimate in Section 8 give the required good-mass conditions \(|r_g|\le k/4\) and \(h|\alpha_g|\le\eta\) except on total weight at most \(\eta\). Since \(kh\asymp M^2\) tends to infinity, (5.2) implies
\[
 \left|\tau\!\left[(\iota\mathcal J y)^* S_N
                            (\iota\mathcal J x)\right]\right|
                  \ge c h .
\]
All Fourier expansions used for the pairing converge in the appropriate \(L^2\) spaces. The selected output is bounded for each fixed radius because the ball is finite; the inputs are bounded elements by the uniform convergence of the factor series at each fixed \(M\) and the finite matrix-label sum. Trace H\"older together with (5.4) and the label norm bounds gives
\[
                  \|S_N\|_{p\to p}\ge c_p M^{\gamma_p}.
\]
For every sufficiently large \(N\), choose \(M=\lfloor(N/C)^{1/8}\rfloor\) with \(C\) the fixed constant in the embedding requirement. Then \(N\ge CM^8,\ M\gtrsim N^{1/8}\), proving the first estimate of (1.1) for \(2<p\le4\). \end{proof}

\begin{proof}[Completion of the proof of Theorem \ref{t-main}]
Propositions \ref{cbprop} and \ref{ordprop} establish both lower bounds at rank two for \(2<p\le4\). For \(p>4\), interpolate the operator at \(2\) (where its norm is one) and \(p\) to exponent \(4\), using \(1/4=(1-\theta)/2+\theta/p\), so \(\theta=\gamma_4/\gamma_p\). The norm at \(p\) for each finite \(N\) is at least the norm at \(4\) to the power \(1/\theta\). Apply this separately for every matrix size and then take the supremum to get both lower bounds with the stated exponents. For \(1<p<2\) use tracial \(L^p\)--\(L^{p'}\) duality: the projections and their amplifications are self-adjoint for the trace pairing because their real Fourier symbol is zero or one. Thus the corresponding norms are identical at dual exponents and \(\gamma_{p'}=\gamma_p\). The case \(p=2\) has norm one as already noted. In rank \(r>2\), the trace-preserving subgroup inclusion of two generators preserves word lengths, so the lower bounds extend with exactly the same constants. This finishes Theorem~\ref{t-main}. The Schauder basis and uniform boundedness principle consequences stated at the outset now follow. \end{proof}

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, proof development, manuscript preparation, bibliographic searches, revision, and \LaTeX{} typesetting. The authors take full responsibility for the content of this paper.

\end{document}